\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1.15in]{geometry}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}
\newtheorem*{theorem}{Theorem}
\newtheorem*{peripherallemma}{Peripheral-cycle lemma}

\hypersetup{pdfauthor={Junho Yeo},pdftitle={The Maximum Number of Tait Colourings of Subcubic Graphs with Terminals}}
\begin{document}

\title[Tait colourings of subcubic graphs with terminals]{The Maximum Number of Tait Colourings\\ of Subcubic Graphs with Terminals}
\author{Junho Yeo}
\address{Independent Researcher}
\email{\href{mailto:i@junho.io}{i@junho.io}}
\urladdr{\url{https://orcid.org/0009-0005-7827-6941}}
\date{21 December 2026}
\thanks{Preprint. Copyright 2026 Junho Yeo. Article:
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
Original code: \href{https://opensource.org/license/mit}{MIT}}

\begin{abstract}
We count Tait colourings of connected simple subcubic graphs with labelled terminals, summing over all terminal assignments. For $b\ge4$ terminals and cycle rank $r$, the maximum is $3\cdot2^{b-3}(2^r+1)$. Every tree attains it at rank zero. At positive rank equality holds precisely when the ordinary $2$-core is a ladder with $r+1$ rungs. In this case we determine the multiplicities of the $15\cdot2^{b-4}$ extendible assignments. We also give sharp bounds for one, two and three terminals and apply the results to triangulated disks.
\end{abstract}
\maketitle

\section{The counting problem}
Let $H$ be a nonempty finite connected simple graph of maximum degree at most three. At each vertex $v$ add $3-\deg(v)$ distinct dangling half-edges, called \emph{terminals}. Write $b$ for the number of terminals and $r=|E(H)|-|V(H)|+1$ for the cycle rank of the ordinary graph. Counting incidences gives $|V(H)|=2r+b-2$. A Tait colouring assigns three labelled colours to the ordinary edges and terminals so that the three colours at each vertex are distinct. Let $c(H)$ be the number of such colourings.

We fix $b$ and $r$, not the terminal colours. Each assignment contributes its number of extensions; compare the multipole states of Fiol and Vilaltella~\cite[Sec.~3]{fiol}. For $b\ge2$ join the terminals to one exceptional vertex, allowing parallel edges and imposing no colour constraint there. Then $c(H)$ is the sum of the entries of the extension vector of Dvo\v r\'ak and Lidick\'y~\cite{cones}, who place these vectors in a colouring count cone in the plane case.

For a 2-connected subcubic graph on $n$ vertices, $n_3$ of degree three, Bessy and Havet~\cite[Theorem~4]{bh} bound the number of proper three-edge-colourings by $3\cdot2^{n-n_3/2}$. The terminal colours are then forced, and $n_3=2r-2$, so their bound is $3\cdot2^{b+r-1}$. For $b\ge2$, summing the estimate in Section~2 over the three colours of one terminal gives $3\cdot2^{b+r-2}$.

Ivanov~\cite{ivanov} determined the maximum for connected simple cubic graphs of given order and counted the colourings of open ladders. His cubic bounds give the positive-rank estimates for two and three terminals by closure. For $b\ge4$ we determine the maximum and all equality cases without assuming planarity. We cite the Russian original.

\begin{theorem}
For $b\ge3$,
\[
c(H)\le U(b,r)=3\cdot 2^{b-3}(2^r+1).
\]
For $b=3$ and $r>0$ the sharper bound is $c(H)\le3\cdot 2^r$. For $b=2$ we have $c(H)\le (3/2)2^r$, and for $b=1$ we have $c(H)=0$. These estimates for two and three terminals are sharp at every feasible positive rank. For $b=3$ and $r=0$, the isolated vertex attains $U(3,0)$.

For $b\ge4$ every tree is extremal at rank zero. For $b\ge4$ and $r\ge1$, equality holds precisely when the ordinary $2$-core is the ladder $P_{r+1}\mathbin{\square}K_2$. Equivalently, start with this ladder and replace a terminal by a leaf with two terminals $b-4$ times.
\end{theorem}

\section{Prescribed terminal colours}

Represent the three colours by the nonzero elements of the field of order four. Three nonzero elements are pairwise distinct if and only if their sum is zero. In the sum of the vertex equations each ordinary edge contributes twice and hence cancels, so the terminal colours sum to zero. Thus no colouring exists for $b=1$, and the two terminal colours agree when $b=2$.

Suppose at least one terminal colour is prescribed and $f$ terminals are free. The number of extensions is at most
\[
2^{r+\max(f-1,0)}.
\]
To see this, first allow zero values. Fix a spanning tree. Choose the values on the $r$ edges outside the tree and on all but one of the free terminals, if any. The sum condition determines the last free terminal. If there are none, the prescribed values must already sum to zero. Successively eliminating leaves determines all tree edges. Thus the affine solution space is empty or has dimension $r+\max(f-1,0)$ over the field of order four.

Starting at a prescribed terminal, choose at each step an unassigned edge or terminal incident with a vertex at which at least one colour is known. Connectivity permits this until all colours are assigned. At each step retain the linear equations and the values fixed so far, deferring the nonzero conditions on the remaining variables. If the resulting affine space is nonempty, its projection onto the next coordinate is a point or the whole field. A point gives at most one choice. In the second case we must exclude zero and the known incident colour, leaving at most two choices, each of which lowers the dimension by one. Thus the number of binary choices along any branch is at most the initial dimension.

\section{A path with connected remainder}
\begin{peripherallemma}
In a finite simple 3-connected graph $J$, for each edge $uv$ and vertex $z\notin\{u,v\}$ there is an induced cycle through $uv$ avoiding $z$ whose vertex complement is connected.
\end{peripherallemma}

For related results on nonseparating induced cycles and ear decompositions see~\cite{cm,schmidt}. Since $J-z$ is 2-connected, it contains a cycle through $uv$. Choose such a cycle $C$ maximising the order of the component $B$ of $J-V(C)$ containing $z$, and subject to this minimising the length of $C$. A chord would shorten the path $P=C-uv$ without shrinking $B$. Thus $C$ is induced.

Any other component $D$ of $J-V(C)$ has at least three neighbours on $P$ by 3-connectivity. No neighbour of $B$ lies strictly between the first and last neighbours of $D$ along $P$: replacing that segment of $P$ by a path through $D$ would add the neighbour to $B$. Mark $u,v$ and all neighbours of $B$ on $P$. The neighbours of $D$ therefore lie in a closed interval between consecutive marks, with at least one in its interior. By the same argument every other component with a neighbour in the interior has all its neighbours on $P$ in that interval. Since $C$ has no chord, deleting the two marks separates the interior from $B$, a contradiction. \qed

\section{The inductive cut argument}

We prove $c(H)\le U(b,r)$ for $b\ge3$ and the two-terminal bound simultaneously by induction on $|V(H)|$. A tree has $6\cdot2^{|V(H)|-1}$ colourings: there are six permutations of the colours at the root and two choices for the forward incidences at each other vertex. This includes the one-vertex case.

\textbf{Bridges.} Cut a bridge, creating a terminal on each side. Write $b_i,r_i,c_i$ for the parameters and count on side $i$. If either side has just one terminal, then $c(H)=0$. Otherwise $b_1+b_2=b+2$, $r_1+r_2=r$ and colour symmetry gives $c(H)=c_1c_2/3$. For $b=2$ both sides have two terminals and the estimate follows by induction. For $b\ge3$ use $U$ on both sides, extending the formula to $U(2,s)=(3/2)(2^s+1)$, a strict upper bound for a two-terminal side. The desired inequality follows from
\[
2(2^{r_1+r_2}+1)-(2^{r_1}+1)(2^{r_2}+1)
 =(2^{r_1}-1)(2^{r_2}-1).
\]
Equality requires equality on both sides and at least one side a tree.

We may now assume that $H$ is bridgeless and is not a tree. It has minimum degree two and is 2-connected: at a cut vertex, each component would require at least two incident edges, contradicting the degree bound. The terminals therefore lie at distinct vertices of degree two.

\textbf{Two-edge cuts.} Suppose a two-edge cut separates a nonempty side $X$ containing none of the original terminals from $Y$. Both sides are connected since $H$ has no bridge. Cutting the two edges creates two terminals on each side, with $r=r_X+r_Y+1$. Apply the two-terminal induction hypothesis to $X$. Each colouring of $X$ prescribes two terminal values on $Y$, leaving $b$ terminals free. The extension estimate gives
\[
c(H)\le (3/2)2^{r_X}2^{r_Y+b-1}=3\cdot2^{r+b-3}.
\]
This bound is strictly less than $U(b,r)$ for $b\ge3$ and equals $(3/2)2^r$ for $b=2$.

\textbf{Choice of a path.} We seek an induced path on $t\ge2$ vertices whose ends, but no internal vertices, carry terminals and whose deletion leaves a nonempty connected graph. For $b=2$ the terminal vertices cannot be adjacent: the two edges from such a pair to the remaining vertices would give the preceding two-edge cut.

For $b=2$, join the terminal vertices by an edge. For $b\ge3$, join a new apex to all terminal vertices. Call the resulting simple graph $J$. Every cut separating vertices of $H$ crosses at least two edges of $H$. A cut of size two in $J$ would cross no new edge, so one side of the cut in $H$ would contain no terminal, a case already excluded. The apex, when present, has degree at least three. Thus $J$ is 3-edge-connected.

In fact $J$ is 3-vertex-connected. It has at least four vertices. When there is an apex, deleting it and at most one other vertex leaves a connected graph by 2-connectivity of $H$. No cubic vertex can separate $J$, since each remaining component would need at least three edges to that vertex. If two cubic vertices separate $J$, each remaining component needs at least three edges to the pair. Hence there are exactly two components with three attachments each, and the separating vertices are nonadjacent. One component sends at least two edges to one separating vertex. Adding that vertex to the component gives a cut of size at most two, a contradiction.

Apply the peripheral-cycle lemma to the added edge when $b=2$, or to an edge incident with the apex when $b\ge3$. Choose $z$ off that edge to ensure a nonempty complement. Removing the added edge or the apex, respectively, from the cycle gives the required path in $H$. In the apex case an internal terminal would give a chord.

\section{Deleting the path}

Each path vertex has one edge to the remaining graph $H'$, called a spoke. Cutting the spokes gives
\[
b'=b+t-2,\qquad r'=r-t+1.
\]
For a colouring of $H'$ write the successive spoke colours as $a_1,\ldots,a_t$. If the left terminal has colour $s$, the successive path colours, including the right terminal, are $s+a_1+\cdots+a_i$. Thus $s$ must avoid all partial sums, including zero. If there are only two distinct partial sums, they alternate between zero and $a_1$, so every increment equals $a_1$. Hence there are two extensions if the spoke colours are constant and at most one otherwise. Let $A$ count the constant-spoke colourings of $H'$. Then $c(H)\le c(H')+A$.

For $b\ge3$, prescribing a common spoke colour leaves $b-2$ terminals free, so the extension estimate gives $A\le 3\cdot 2^{r'+b-3}$. By induction $c(H')\le U(b',r')$, and
\[
U(b,r)-U(b',r')-3\cdot 2^{r'+b-3}
 =3\cdot2^{b-3}(2^{t-2}-1)(2^{r'}-1)\ge0.
\]

For $b=2$ we have $t\ge3$, and induction gives $c(H')\le 3\cdot2^{t-3}(2^{r'}+1)$. Subtracting this bound from $(3/2)2^r$ leaves $3\cdot2^{t-3}(2^{r'}-1)$. Constant spokes are impossible for odd $t$ by the sum condition, which also covers a singleton remainder ($t=3$). If $H'$ is a larger tree, each leaf has two terminals and their colours must differ. In the remaining case $t\ge4$ and $r'\ge1$. The extension estimate gives $A\le3\cdot2^{r'}$, which suffices since $2^{t-3}(2^{r'}-1)\ge 2^{r'}$. This completes the induction.

\section{Sharpness at two and three terminals}
Colour permutations act freely on Tait colourings, since every vertex sees all three colours. Thus $c(H)$ is divisible by six. For $b=3$ and $r>0$, the largest multiple of six below the odd number $U(3,r)=3(2^r+1)$ is $3\cdot 2^r$. A triangle attains the bound of six at $r=1$. At $r=0$ the isolated vertex has six colourings.

For $b=2$, simplicity forces $r\ge2$: the order is $2r$, and at $r=1$ two vertices cannot support the required number of edges. At rank two take $K_4$ minus an edge, with a terminal at each exposed end. Since the terminal colours agree, restoring the edge gives a bijection with the six colourings of $K_4$. To increase the rank by one, extend the two terminals to two distinct new vertices, join these vertices by an edge and put a new terminal at each. This adds two vertices and three ordinary edges. Each old colouring has exactly two extensions, one for each possible colour of the joining edge. Closing the new terminals produces the parallel pair in Ivanov's construction~\cite[Appendix~B, p.~50]{ivanov}; see also the doubling step in the proof of~\cite[Theorem~9]{bh}. Thus $(3/2)2^r$ is sharp for every $r\ge2$. Replacing either terminal by a leaf with two terminals doubles the count without changing the rank, attaining the three-terminal bound for all $r\ge2$.

For comparison, Ivanov~\cite[Lemma~3.1 and Theorem~3.1(2)]{ivanov} gives both bounds by closure. At positive rank the two terminals must be at distinct vertices in any colourable graph. Joining them by an edge preserves the count and gives a cubic graph on $2r$ vertices with at most one parallel pair. For three terminals, parity forces distinct colours. Joining them to one new vertex preserves the count and gives a cubic graph on $2(r+1)$ vertices, again with at most one parallel pair since the graph is connected and $r>0$. Ivanov's bound on $2s$ vertices is $3\cdot2^{s-1}$. With $b\ge4$ the new vertex would not be cubic.

\section{Equality without a plane embedding}

Suppose $b\ge4$, $r>0$ and $c(H)=U(b,r)$. At every bridge cut one side must be a tree and the other must retain the full rank. The positive-rank side has at least four terminals since the two- and three-terminal bounds are strict relative to $U$. After pruning leaves, any remaining bridge would have a cycle on each side. Thus we obtain a bridgeless core $H_0$ of rank $r$ with $b_0\ge4$ terminals. Restoring a leaf replaces one terminal by two, so
\[
 c(H)=2^{b-b_0}c(H_0),\qquad U(b,r)=2^{b-b_0}U(b_0,r).
\]
It remains to characterise equality for $H_0$ and, in particular, to show that $b_0=4$.

The two-edge-cut estimate excludes a cut of two edges with a terminal-free side, so the apex argument applies. A rank-one core is a cycle of length $b_0$. It has $2^{b_0}+2(-1)^{b_0}$ colourings by~\cite[Proposition~1]{bh}, since the terminal colours are forced. This equals $U(b_0,1)$ only for the four-cycle.

Suppose $r\ge2$. The core has $2r-2$ cubic vertices and $b_0$ vertices of degree two. By connectedness some vertex $x$ of degree two is adjacent to a cubic vertex $w$. In the apex construction choose a peripheral cycle through the edge from the apex to $x$ avoiding the other neighbour of $x$ in the core. The resulting path begins $x,w$ and has $t\ge3$. Applying the identity of Section~5 to $H_0$ now forces $r'=0$ at equality. Thus $H'$ is a tree $T$ with $t$ prescribed spokes and $f=b_0-2$ free terminals. For each common spoke colour $\alpha$, the bound of $2^{f-1}$ extensions on $T$ must be attained.

A common spoke colour is realisable, so no vertex has two spokes. Every ordinary leaf has one spoke and one free terminal: without a spoke its only ordinary edge would be a bridge of the core. In particular $T$ has at least $t$ vertices. We show that $T$ is a path and every internal path vertex has a spoke.

Choose a free terminal as a sink and orient the tree towards it. Process the vertices from the leaves inwards. Each free terminal other than the sink gives at most one binary choice: at a leaf the spoke colour is prescribed, and at a degree-two vertex the incoming edge colour is known. A degree-two vertex with a spoke has at most one continuation. At a branch the two incoming colours must differ and then determine the outgoing colour. The other two incidences at the sink determine its colour if an extension exists. Fix an order for each pair of choices. Each colouring now determines a binary string of length $f-1$, and each string reconstructs at most one colouring. Equality requires every string to yield a colouring, whichever free terminal we choose as the sink.

If $T$ has a branch, take a leaf terminal as sink and choose a branch furthest from it. Two paths from leaves feed this branch without further branching. On each path alternate the two colours other than $\alpha$, choosing the order so that the two edges entering the branch have the same colour. Give any free internal terminal on these paths colour $\alpha$. Fix the corresponding bits on these paths. No choice of the remaining bits can extend the colouring through the branch, contradicting equality. If $T$ is a path with an internal free terminal, take that terminal as sink. The two incoming paths can again end in the same colour. Thus $T$ is a path with one spoke at every vertex and only its two end terminals free. It follows that $b_0=4$ and the core consists of two $t$-vertex paths joined by a perfect matching.

Equality in $c(H_0)\le c(H')+A$ requires every colouring of the second path with a nonconstant spoke sequence to extend to the first: each has at most one extension, while the constant sequences already contribute two each. For distinct colours $\alpha,\beta$, a consecutive triple $\alpha,\beta,\alpha$ is impossible, since its two internal edges would both be forced to the third colour. In contrast, we can put $\beta$ at one endpoint and $\alpha$ elsewhere, or $\beta$ at two consecutive vertices and $\alpha$ elsewhere. In the latter case use the third colour at each interface with an $\alpha$-run, colour the edge between the two $\beta$'s by $\alpha$, then alternate along each $\alpha$-run. The end terminals complete the colouring.

Taking $\beta$ at just one endpoint shows that the matching sends endpoints to endpoints: an internal image would give the forbidden triple. The two consecutive $\beta$'s force adjacent vertices to have adjacent images: for $t\ge3$ every adjacent pair contains an internal vertex, whose image would otherwise be an isolated internal $\beta$. Thus the matching identifies the path orders up to reversal.

Conversely the ordinary ladder with $t\ge2$ rungs has $3\cdot 2^t+6$ colourings~\cite[Corollary~2.1 and Theorem~2.1]{ivanov}. The second path with its two end terminals and $t$ spokes is a tree with $3\cdot 2^t$ colourings. Copying the rail and end colours gives an extension to the first path. A second extension exists exactly for the constant-spoke colourings: three choices of the common colour and two ways to alternate the others along the path. Thus the count is $U(4,t-1)$. Each restored leaf doubles the count, as required. \qed

\newpage
\section{Terminal multiplicities on extremal graphs}

Let $H$ be an extremal graph with $b\ge4$ and $r>0$. For the bare ladder the multiplicities below are coefficients in Ivanov's gluing formula~\cite[pp.~40--42]{ivanov}. We derive them by counting walks and then account for the attached trees. Put $t=r+1$ and $L=2^{b-4}$. Each extendible assignment to the $b$ terminals induces a pair of colours at each end of the ladder. Reading both pairs in the same rail order gives the following classification.
\begin{center}
\begin{tabular}{@{}lcc@{}}
\hline
Left and right pairs & Assignments & Extensions per assignment\\
\hline
$(x,y)$, forced right pair, $x\ne y$ & $6L$ & $1$\\
$(x,x)$, $(x,x)$ & $3L$ & $(2^t+2(-1)^t)/3$\\
$(x,x)$, $(y,y)$, $x\ne y$ & $6L$ & $(2^t-(-1)^t)/3$\\
\hline
\end{tabular}
\end{center}

Indeed, if two distinct colours enter a rung, its colour is forced and the outgoing pair is the reverse of the incoming pair. Thus the right pair is $(x,y)$ for even $t$ and $(y,x)$ for odd $t$. Equal inputs give equal outputs of either other colour, each determining the rung. The common colour therefore makes a walk of length $t$ on $K_3$. With $J$ the all-ones matrix of order three, the walk counts are the entries of
\[
 (J-I)^t=2^tJ/3+(-1)^t(I-J/3).
\]
Both entry values are positive for $t\ge2$. The rows record types, not necessarily distinct multiplicities. Finally, restoring a leaf replaces a terminal by the other two colours in either order. The missing colour recovers the old terminal uniquely. Each step therefore duplicates each assignment without changing its multiplicity. There are $b-4$ steps, hence $15L$ assignments in all. Their weighted sum is $L(6+3\cdot2^t)=U(b,r)$.

\section{Return to disks}

Let $G$ be a finite simple 2-connected plane graph on $N$ vertices, with outer cycle of length $b$ and all bounded faces triangular. Its weak dual $H$ has one vertex per bounded face, one edge per shared side and a terminal at each boundary side. Two bounded triangles cannot share two sides. Curves between face interiors avoiding vertices show connectivity. Euler's formula gives $2N-b-2$ vertices and $3N-2b-3$ ordinary edges in $H$, so $r=N-b$.

Identify the vertex colours with the additive group of the four-element field. Edge differences give three different nonzero colours on each bounded triangle. Conversely these differences integrate after choosing a base colour, since the bounded face cycles generate the cycle space. Thus $P(G,4)=4c(H)$, in the notation of the chromatic polynomial; compare~\cite[Observation 3]{cones}. In particular
\[
 P(G,4)\le 3\cdot2^{N-1}+3\cdot2^{b-1}.
\]
Equality holds precisely when $N=b$ or the ordinary $2$-core of $H$ is the ladder with $N-b+1$ rungs. For $b=3<N$ the sharper three-terminal estimate gives $P(G,4)\le3\cdot2^{N-1}$, a gap of at least twelve.

For $r>0$ and $b\ge4$, take a path on $r+2$ vertices and place two nonadjacent hubs on opposite sides, each joined to every path vertex. The two rows of triangles give the ladder. Attaching $b-4$ triangles successively along exposed edges adds leaves to the dual and gives equality. The criterion concerns a given embedding; it does not reconstruct one from the abstract graph.

For a disk attaining equality with $N>b\ge4$, exactly $60\cdot2^{b-4}$ lists of boundary vertex colours extend. Each extendible terminal assignment gives four lists, one for each starting colour around the boundary. Once the starting colour is fixed, each Tait colouring gives exactly one extension, so the last column of the table applies without a factor of four. For example, the wheel on five vertices has 60 extendible lists and 72 colourings. When $N=b$, every vertex lies on the boundary and the weak dual is a tree. There are then $4U(b,0)=3\cdot2^b$ extendible lists, each with one extension.

\section{Checks and scope}
The proofs use neither enumeration nor a computational form of the Four Colour Theorem. The census covers 27,525 unlabelled connected simple subcubic graphs of order at most 12. A second check uses the same generator and colouring counter to test the ladder-core criterion on the 25,383 graphs with at least four terminals. A separate enumeration compares all terminal multiplicities and boundary lists in 469 cases: for each $2\le t\le8$ it covers the 67 ordered forests obtained by adding at most three leaves in total at the four labelled terminal positions.

\subsection*{Proof materials}
The Lean model uses numbered vertices and incidence labels for ordinary edges and terminals. The formal proofs cover the upper bounds, families attaining them and the ladder criterion after leaf deletion. For disks, the formal argument assumes a bounded-face table satisfying the incidence, connectedness and Euler conditions. The manuscript derives the terminal multiplicities and boundary-list counts, with finite checks in the supplement.

\section*{Use of AI tools}
OpenAI ChatGPT and Codex, including GPT-6.3 Astra agents, assisted with
developing mathematical arguments, searching the literature, programming,
formalising and reviewing the proofs in Lean, and drafting and revising the
manuscript. The author directed the work and takes responsibility for the
manuscript.

\renewcommand{\bibliofont}{\normalfont\normalsize}
\bibliographystyle{amsplain}

\begin{thebibliography}{9}
\bibitem{bh} S. Bessy and F. Havet. \emph{Enumerating the edge-colourings and total colourings of a regular graph}. J. Comb. Optim. \textbf{25} (2013), no.~4, 523--535. \href{https://doi.org/10.1007/s10878-011-9448-5}{doi:10.1007/s10878-011-9448-5}. Numbering as in \href{https://inria.hal.science/hal-00821598v1}{HAL: hal-00821598v1}.
\bibitem{cm} J. Cheriyan and S. N. Maheshwari. \emph{Finding nonseparating induced cycles and independent spanning trees in 3-connected graphs}. J. Algorithms \textbf{9} (1988), 507--537. \href{https://doi.org/10.1016/0196-6774(88)90015-6}{doi:10.1016/0196-6774(88)90015-6}.
\bibitem{cones} Z. Dvo\v r\'ak and B. Lidick\'y. \emph{Coloring count cones of planar graphs}. J. Graph Theory \textbf{100} (2022), no.~1, 84--100. \href{https://doi.org/10.1002/jgt.22767}{doi:10.1002/jgt.22767}. \href{https://arxiv.org/abs/1907.04066v2}{arXiv:1907.04066v2}.
\bibitem{fiol} M. A. Fiol and J. Vilaltella. \emph{Some results on the structure of multipoles in the study of snarks}. \href{https://arxiv.org/abs/1308.0480}{arXiv:1308.0480}.
\bibitem{ivanov} M. P. Ivanov. \emph{An exact bound on the number of proper 3-edge-colorings of a connected cubic graph}. Zap. Nauchn. Sem. POMI \textbf{497} (2020), 26--52 (in Russian). \href{https://www.mathnet.ru/eng/znsl7026}{Math-Net: znsl7026}. English translation: \href{https://doi.org/10.1007/s10958-023-06667-9}{J. Math. Sci. \textbf{275} (2023), no.~2, 130--146}.
\bibitem{schmidt} J. M. Schmidt. \emph{Mondshein sequences (a.k.a. (2,1)-orders)}. \href{https://arxiv.org/abs/1311.0750v4}{arXiv:1311.0750v4}.
\end{thebibliography}

\end{document}